\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Reed-Muller Hashing Achieves the Shannon Rate for Bernoulli Sources},
  pdfauthor={Guy Zyskind},pdfsubject={Information theory and randomness extraction}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\RM}{\operatorname{RM}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\eps}{\varepsilon}
\newcommand{\KL}{D}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\title{\bfseries\fontsize{17}{20}\selectfont Reed--Muller Hashing Achieves the Shannon Rate\\[3pt]for Bernoulli Sources}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
How many nearly uniform bits can a fixed Reed--Muller parity-check matrix
extract from independent Bernoulli$(p)$ bits? Pathegama and Barg proved
vanishing relative entropy at output rates below $4p(1-p)$ and asked
whether one can reach the binary entropy $h_2(p)$. We prove that every
rate below $h_2(p)$ is attainable. For block length $n=2^m$ and a fixed
positive gap to this limit, the total relative entropy in bits is at most
$\exp(-2^{\Omega(\sqrt m)})$. The map uses $O(n\log n)$ binary additions
and no random seed.

We first bound how well a test can distinguish a syndrome from its
translate by one column. A decomposition of the Bernoulli law controls
the low-degree part of such tests on random hyperplanes. We then
approximate the square root of the syndrome density by characters of low
weight and bound their Gram matrix under the syndrome law. Signed
projections associated with partitions into parallel affine subspaces
amplify the resulting variation bound. The theorem gives strong secrecy
at all rates below the secrecy capacity of the binary symmetric wiretap
channel with nested Reed--Muller codes. It also gives vanishing block
error below capacity on binary pure-state channels.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
The author directed a search for open questions in information theory
and privacy. He asked how new techniques might overcome limitations in
earlier work and selected the Reed--Muller extraction question for a
complete proof, with publication conditional on checking the argument.

OpenAI's Codex (GPT-6) identified the question of Pathegama and Barg
through CryptoFrontierAtlas. It proposed adapting the amplification
strategy of Abbe and Sandon to syndrome distributions. It developed
the projection, Gram matrix and parallel slice arguments, derived the
channel consequences, and wrote the manuscript, Lean proofs and exact
finite checks. Appendix~\ref{sec:formal} describes the scope of the
formal verification.

\clearpage
\pagenumbering{arabic}
\section{Introduction}

Let $X$ consist of $n$ independent bits with probability $p$ of being one.
Can a fixed Reed--Muller parity-check matrix extract nearly $nh_2(p)$
uniform bits from $X$ with a total entropy deficit tending to zero?
Pathegama and Barg~\cite[Theorem IV.2 and Section V]{PB} proved a sufficient
output rate condition of $R<4p(1-p)$ and posed the question for Shannon
entropy. We prove that $R<h_2(p)$ suffices.

Write $\log=\log_2$ and $h_2(p)=-p\log p-(1-p)\log(1-p)$, with the usual
convention at zero. For a law $P$ on $k$ bits and the uniform law $U_k$,
the error is $\KL(P\Vert U_k)=k-H(P)$ in bits. We measure the deficit
of the entire output. For example, at $p=0.1$ the earlier sufficient
threshold is $0.36$, whereas $h_2(p)=0.468995\ldots$. The result thus
includes a limiting rate of $0.45$ for this source.

Index the $n=2^m$ coordinates by the points of $\F_2^m$. Let $H_{m,r}$
have as rows the evaluations of all squarefree monomials of degree at
most $r$, and set
\[
 C_{m,r}=\RM(m,r)=\operatorname{row}(H_{m,r}),\qquad
 k(m,r)=\sum_{j=0}^r\binom mj .
\]
The full monomial evaluation matrix is triangular in an order extending
inclusion, with ones on the diagonal. Thus $H_{m,r}$ has rank $k(m,r)$.
Two monomials whose degrees sum to less than $m$ have orthogonal
evaluation vectors, since the sum of their product is even. Counting
dimensions shows that $\ker H_{m,r}=C_{m,m-r-1}$ for $r<m$. Throughout,
the rate refers to the output dimension divided by $n$. The code whose
parity checks we use has the complementary rate.

\begin{theorem}\label{th:main}
Fix $0<p<1$ and let $X$ have independent Bernoulli$(p)$ coordinates.
If $0\le r=r(m)<m$ and
\[
 \limsup_{m\to\infty} \frac{k(m,r)}{2^m}<h_2(p),
\]
then for some $c>0$ and all sufficiently large $m$, with $k=k(m,r)$,
\[
 \KL(P_{H_{m,r}X}\Vert U_k)\le \exp(-2^{c\sqrt m}).
\]
The conclusion holds for every full-rank parity-check matrix of
$C_{m,m-r-1}$.
\end{theorem}

Two full-rank parity-check matrices of the same code differ by an
invertible row transformation. The largest increment in $k(m,r)/2^m$
is $O(m^{-1/2})$ by the central binomial coefficient estimate, so one
can approach any fixed rate below $h_2(p)$. Conversely, a deterministic
map cannot increase entropy. If its deficit vanishes, then
$k\le nh_2(p)+o(1)$. The particular matrix above computes the subset
sums $\bigoplus_{T\supseteq S}X_T$ for $|S|\le r$, identifying points
with their supports. Adding the entry for $S\cup\{j\}$ to that for $S$
whenever $j\notin S$, one coordinate $j$ at a time, evaluates all sums
in $mn/2$ XORs and $n$ bits of storage.

\pa{Prior work}
Pathegama and Barg~\cite{PBsmooth,PB} proved smoothing results for
binary linear codes, including the Shannon bound above and optimal
Reed--Muller rates for integer R\'enyi orders at least two. Their
smoothing formulation adds noise to a uniform codeword. The resulting
law is constant on cosets, so its divergence from uniform is exactly
the divergence of the noise syndrome. Our question concerns the
degree-ordered Reed--Muller family. Other explicit families, including
suitable polar codes, already give Shannon smoothing~\cite{PBsmooth}.

Reeves and Pfister~\cite{RP} proved vanishing bit error below capacity
on binary memoryless symmetric channels. Abbe and Sandon~\cite{AS}
obtained vanishing block error. We use their strategy of passing from
restrictions to low weights and then to a grid of affine subspaces.
The decoding theorem by itself does not supply the required smoothing
statement. A remark after Theorem~1 of~\cite{AS} mentions secrecy for
both binary symmetric and pure-state channels. The dual of reliable
classical binary symmetric transmission gives secrecy on the pure-state
side. For secrecy on the binary symmetric side one needs the reverse
pairing~\cite{Renes,Reng}. Pathegama and Barg~\cite[Remark 6]{PBsmooth}
discuss this distinction. Mandal and Pfister~\cite{MP} establish recovery
of any prescribed $2^{o(\sqrt m)}$ bits below capacity on symmetric
binary-input classical--quantum channels and single out the pure-state
block question. Section~\ref{sec:apps} gives both consequences directly
from the syndrome law.

\pa{Proof idea}
We omit one input bit and compare the resulting syndrome distribution
with its shift by the missing column. A positive conditional entropy
per bit puts a uniform bound on the quality of any test for the shift.
On a random hyperplane through the omitted point, a smaller test can
replace the global test in an inner product. Averaging these replacements
attenuates all nonconstant Fourier coefficients. Splitting the bias
into two independent sources of flips makes this contraction much
stronger at low degrees.

The shift estimate concentrates the Fourier energy of the square root
of the output density on low-weight codewords. Their characters are
almost orthogonal even under the actual output law. We use this fact
to control variation. Finally, in a partition into parallel slices, the
input bits on different slices are independent. Terms that use the
deviation from uniform on many slices are therefore very small. By
retaining only terms that use few slices in each of several partitions,
we restrict the remaining spectrum to low weights and obtain an error
small enough for total relative entropy.

\section{A test for a single shift}\label{sec:shift}

Complementing all input bits translates the output. When $p=1/2$ the
output is uniform by full rank. We may therefore take $0<p<1/2$.
We vary the dimension $d$ while keeping $r$ fixed. Write $h_x$ for the
column of $H_{d,r}$ at $x\in\F_2^d$ and $e=h_0$. With independent
Bernoulli$(v)$ inputs, put
\[
 Y=\sum_{x\ne0} h_x X_x,\qquad G=\F_2^{k(d,r)} .
\]
We call a real function $f$ on $G$ antisymmetric if $f(y+e)=-f(y)$.
Define
\begin{equation}\label{eq:test}
 a_d(v)=\sup_f\frac{(\E f(Y))^2}{\E[f(Y)^2]},
\end{equation}
where $f$ ranges over antisymmetric functions with positive denominator.
The dependence on $r$ is suppressed. A value close to zero expresses
insensitivity to the shift by $e$.

\begin{lemma}\label{lem:pair}
For the law $P$ of $Y$, set
\[
 A(y)=\frac{P(y)-P(y+e)}{P(y)+P(y+e)},
\]
taking zero on null pairs. Then $\E[f(Y)A(Y)]=\E f(Y)$ for every
antisymmetric $f$, and $\E A(Y)=\E[A(Y)^2]=a_d(v)$.
If $k(d,r)/2^d\le h_2(v)-\delta$ for $\delta>0$, then
\[
 a_d(v)\le 1-2h_2^{-1}(\delta),
\]
where the inverse takes values in $[0,1/2]$.
\end{lemma}

\begin{proof}
Sum over the pairs $\{y,y+e\}$. A pair of masses $u,w$ contributes
$(u-w)f(y)$ to each side of the first identity. Taking $f=A$ gives the
moment identity, and Cauchy--Schwarz gives the supremum, including the
case when $A$ vanishes almost surely.

The full syndrome leaves conditional entropy
\[
 H(X\mid H_{d,r}X)=2^dh_2(v)-H(H_{d,r}X)\ge 2^d\delta .
\]
Every affine bijection of the evaluation points acts on the rows by an
invertible change of basis, since substitution preserves the degree
bound. The conditional entropies of the individual bits are thus equal.
Conditional subadditivity gives $H(X_0\mid Y+eX_0)\ge\delta$.

In the binary channel $b\mapsto Y+eb$, the conditional entropy of the
input given the output is concave in the prior and symmetric about the
uniform prior. Symmetry follows from translation by $e$. Hence for an
independent fair bit $B$ we have $H(B\mid Y+eB)\ge\delta$. Its posterior
sign mean at output $y$ is $A(y)$. Since $A^2$ is invariant under the
shift, the minimum probability of a wrong decision satisfies
\[
 h_2^{-1}(\delta)\le P_{\rm err}
   =\tfrac12(1-\E|A(Y+eB)|)\le\tfrac12(1-a_d(v)).
\]
The first inequality is the binary entropy bound on the error, obtained
by conditioning on the output and applying concavity of $h_2$.
\end{proof}

\subsection{Restriction to a hyperplane}

Let $S$ be a linear hyperplane through $0$ in $\F_2^d$ and identify
it linearly with $\F_2^{d-1}$. The restricted evaluation matrix has the
same row space as $H_{d-1,r}$. Indeed, restriction preserves degree,
and every polynomial in the smaller space extends by composing with
a linear projection. Thus its column map has the form
$H_{d,r}|_S=L_SH_{d-1,r}$ with $L_S$ injective. In particular, $L_S$
takes the smaller origin column to $e$. This row-space argument also
applies to affine subspaces of any dimension, using affine coordinates.

Write $A_S$ for the smaller extremizer of Lemma~\ref{lem:pair} evaluated
on the bits indexed by $S\setminus\{0\}$. It is a random variable on the
whole input space. Given all bits outside $S$, a global test $f(Y)$
becomes an antisymmetric test on the smaller syndrome, since the outside
contribution is fixed. Consequently $\E[f(Y)A_S]=\E f(Y)$. Averaging
over a uniform hyperplane and applying Cauchy--Schwarz gives
\begin{equation}\label{eq:projection}
 a_d(v)\le \norm{\E_S A_S}_2^2 .
\end{equation}
Here the norm uses the product input law of bias $v$.

For a subset $I$ of the nonzero points, use the orthonormal product basis
\[
 \psi_{I,v}(X)=\prod_{x\in I}\frac{X_x-v}{\sqrt{v(1-v)}} .
\]
The coefficient $\widehat A_S(I)$ vanishes unless $I\subseteq S$.
Cauchy--Schwarz therefore implies
\begin{equation}\label{eq:support}
 \big(\E_S\widehat A_S(I)\big)^2
 \le \Prob_S(I\subseteq S)\,\E_S\widehat A_S(I)^2 .
\end{equation}
If $I$ spans dimension $b$, a uniform nonzero linear form defining
$S$ vanishes on $I$ with probability $(2^{d-b}-1)/(2^d-1)\le 2^{-b}$.
This is at most $1/2$ for nonempty $I$. With $a=a_{d-1}(v)$, the
constant coefficient of $A_S$ is $a$ and its squared norm is $a$.
Parseval and~\eqref{eq:projection} give the first contraction
\begin{equation}\label{eq:coarse}
 a_d(v)\le a^2+\tfrac12(a-a^2)=\tfrac12(a+a^2).
\end{equation}

\subsection{A stronger contraction at fixed bias}

Large sets $I$ span many dimensions, so~\eqref{eq:support} gives a
stronger bound on their contribution. To handle small sets we bound their Fourier
mass using a second bias.

\begin{lemma}\label{lem:split}
Let $0<u<v<1/2$ and
\[
 \theta=\frac{v-u}{1-2u},\qquad
 \rho^2=\frac{(1-2u)^2\theta(1-\theta)}{v(1-v)}
       =\frac{(v-u)(1-u-v)}{v(1-v)} .
\]
Then $0<\rho<1$ and for every integer $D\ge0$,
\begin{equation}\label{eq:fine}
 a_d(v)\le a_{d-1}(v)
       \left(\rho^{-2D}a_{d-1}(u)+\frac{1}{D+2}\right).
\end{equation}
\end{lemma}

\begin{proof}
On the nonzero points of the smaller space write $X=B+Z$ over $\F_2$,
with independent product vectors of biases $u$ and $\theta$. The resulting
bias is $v$. For any function $F$ obtained by applying an antisymmetric
test to the smaller punctured syndrome, fixing $Z$ leaves an antisymmetric
test of the syndrome of $B$. By~\eqref{eq:test},
\[
 \E_Z\big[(\E_B F(B+Z))^2\big]\le a_{d-1}(u)\E[F(X)^2].
\]
For each coordinate, $\E_B[X_x-v\mid Z]=(1-2u)(Z_x-\theta)$.
Independence gives
$\E_B[\psi_{I,v}(B+Z)\mid Z]=\rho^{|I|}\psi_{I,\theta}(Z)$.
The variance identity $v(1-v)=u(1-u)+(1-2u)^2\theta(1-\theta)$
gives $0<\rho<1$. Parseval now yields
\[
 \rho^{2D}\sum_{|I|\le D}\widehat F(I)^2
 \le \sum_I \rho^{2|I|}\widehat F(I)^2
 \le a_{d-1}(u)\norm{F}_2^2 .
\]
Use this with $F=A_S$ for each hyperplane. For $|I|>D$ the span
contains at least $D+2$ points, counting zero. Its dimension is at least
$\log(D+2)$, so the probability in~\eqref{eq:support} is at most
$1/(D+2)$. Sum~\eqref{eq:support} over the two ranges and use
$\norm{A_S}_2^2=a_{d-1}(v)$ in~\eqref{eq:projection}.
\end{proof}

\begin{lemma}\label{lem:boost}
Under the assumptions of Theorem~\ref{th:main} with $p<1/2$, there
are constants $b,c_0>0$ such that, for $L=\lfloor b\sqrt m\rfloor$
and $B_m=\sqrt m\log m$, all sufficiently large $m$ satisfy
\begin{equation}\label{eq:boost}
 a_d(p)\le 2^{-c_0 B_m}\qquad(m-L\le d\le m).
\end{equation}
\end{lemma}

\begin{proof}
Choose a fixed $u<p$ with $h_2(u)>\limsup_m k(m,r)/2^m$ and $u>0$.
At fixed $r$, decreasing $d$ by one increases the rate by
$2^{-d}\binom{d-1}{r}=O(d^{-1/2})$. Thus we can choose $b$ small enough
that throughout $m-3L\le d\le m$ the rate is at most $h_2(u)-\delta$
for a fixed $\delta>0$. In particular $r<d$ throughout this interval.

By Lemma~\ref{lem:pair}, $a_d(u)\le 1-\eta$ for
$\eta=2h_2^{-1}(\delta)>0$. By~\eqref{eq:coarse},
$a_d(u)\le(1-\eta/2)a_{d-1}(u)$ whenever both dimensions lie in
the interval. Starting at $m-3L$, we obtain
$a_d(u)\le\exp(-\eta L/2)$ throughout $[m-2L,m]$.

In~\eqref{eq:fine} take $v=p$ and
$D=\lfloor m^{1/4}\rfloor$. Since $\rho$ is fixed,
\[
 \rho^{-2D}\exp(-\eta L/2)+(D+2)^{-1}\le m^{-1/5}
\]
for all sufficiently large $m$. For each $d\in[m-L,m]$, iterate from
$d-L$ to $d$, always at bias $p$. This gives $a_d(p)\le m^{-L/5}$,
which implies~\eqref{eq:boost}.
\end{proof}

\section{From one shift to the whole syndrome}\label{sec:whole}

We need a count of words whose weight is a very small fraction of the
block length. We include the argument to specify the uniformity in $d$
and the range of cutoffs used twice below.

\begin{lemma}\label{lem:weights}
Suppose $d=m-O(\sqrt m)$, $0\le r\le m/2+O(\sqrt m)$, and
$\lambda>0$, $0<z<1$ are fixed. For $B_m=\sqrt m\log m$,
\begin{equation}\label{eq:weights}
 \sum_{\substack{c\in C_{d,r}\\0<\wt(c)\le 2^{d-\lambda B_m}}}
 z^{\wt(c)}
 \le \exp(-2^{\Omega(m)}).
\end{equation}
The estimate is uniform for fixed constants in the bounds on $d,r$.
\end{lemma}

\begin{proof}
We use the derivative method of Kaufman, Lovett and Porat~\cite{KLP}
and Sberlo and Shpilka~\cite{SS}, in the range of low weights used
by Abbe and Sandon~\cite{AS}. A nonzero polynomial of degree at most
$r$ has weight at least $2^{d-r}$. Indeed write it as $f_0+x_d f_1$.
If $f_1\ne0$, the weight is at least that of $f_1$, of degree at most
$r-1$ on $d-1$ variables. Otherwise the weight doubles from $f_0$.
This proves the bound by induction, starting at $r=0$ or $r=d$.

Fix $\lfloor\lambda B_m\rfloor\le\ell\le r$. If the range is empty
there is nothing to count. Let $f$ have weight at most $2^{d-\ell}$,
and take $j=\ell-2$ directions $v_1,\ldots,v_j$ sampled
independently and uniformly from $\F_2^d$. The order-$j$ additive derivative at $x$ is
\[
 \sum_{A\subseteq\{1,\ldots,j\}} f\Big(x+\sum_{i\in A}v_i\Big)
 \quad\text{in }\F_2 .
\]
Every nonempty subset sum is uniform. By a union bound the derivative
agrees with $f(x)$ except with probability at most
$(2^j-1)2^{-\ell}\le1/4$. Take the majority of an odd number $N$
of independent such derivatives. The probability of a wrong majority
at a point is at most $\exp(-N/8)$ by Hoeffding's inequality.
Taking $N$ between $8d+1$ and $8d+3$ and summing over the $2^d$
points shows that some list recovers $f$ everywhere.

Each difference lowers degree by at least one. A derivative vanishes
if the chosen directions are linearly dependent, since each sum appears
an even number of times. Otherwise it is invariant under their span.
In fixed coordinates on the quotient it has degree at most $r-j$ in
$d-j$ variables. Describing a derivative takes at most
$1+dj+k(d-j,r-j)$ bits including the directions. Hence the logarithm
of the number of possible $f$ is at most
\[
 O(d)\big(1+dj+k(d-j,r-j)\big)=o(2^{d-\ell})
\]
uniformly in $\ell$. Indeed $d-2r+j\ge j/2$ for all sufficiently large
$m$, so a binomial tail bound gives
$k(d-j,r-j)\le 2^{d-j}\exp(-\Omega(j^2/d))$.
Here $j^2/d=\Omega((\log m)^2)$ and $d-\ell\ge d-r\ge m/3$ eventually.
On $2^{d-\ell-1}<\wt(c)\le 2^{d-\ell}$ each summand is at most
$z^{2^{d-\ell-1}}$. The count just obtained and summation over these
intervals give~\eqref{eq:weights}.
\end{proof}

The rate bound in Theorem~\ref{th:main} implies $r\le m/2+O(\sqrt m)$
by binomial concentration, since the rate stays bounded away from one.
We write $\norm{\mu}_1=\sum_y|\mu(y)|$ for a signed measure. For functions
on a syndrome group, the inner product and $L_2$ norm in the rest of
this section use the uniform law $U$ on that group.

\begin{lemma}\label{lem:variation}
With $L,B_m$ as in Lemma~\ref{lem:boost}, there is a constant $\gamma>0$
such that for all sufficiently large $m$ and $m-L\le d\le m$,
\begin{equation}\label{eq:variation}
 \norm{P_{H_{d,r}X}-U}_1\le 2^{-\gamma B_m},
\end{equation}
where $X$ has $2^d$ independent Bernoulli$(p)$ coordinates.
\end{lemma}

\begin{proof}
Let $P$ now be the law of the \emph{full} syndrome on
$G=\F_2^{k(d,r)}$ and put $g=\sqrt{|G|P}$. Each character is indexed
by a word $c=wH_{d,r}$ of $C_{d,r}$ via $\chi_c(y)=(-1)^{w\cdot y}$.
In particular $\chi_c(h_x)=(-1)^{c_x}$. We use
$\widehat g(c)=\E_U[g\chi_c]$, so $\sum_c\widehat g(c)^2=1$.

\pa{Energy at high weights}
For each $x$, Parseval applied to translation by $h_x$ gives
\begin{equation}\label{eq:affinity}
 2\sum_{c:c_x=1}\widehat g(c)^2
   =1-\sum_y\sqrt{P(y)P(y+h_x)}\le a_d(p).
\end{equation}
To see the inequality, first omit the bit at $x$. For each pair of
masses $u,w$ in the punctured law, the deficit in affinity is
$(\sqrt u-\sqrt w)^2\le(u-w)^2/(u+w)$, with zero on a null pair.
The upper bounds sum to $a_d(p)$ by Lemma~\ref{lem:pair} and affine
symmetry. Restoring the bit replaces the two masses by
$(1-p)u+pw$ and $(1-p)w+pu$. Their product increases by
$p(1-p)(u-w)^2$, so the deficit can only decrease.

Take $W=2^{d-\lambda B_m}$ for a fixed $0<\lambda<c_0$. Summing
\eqref{eq:affinity} over $x$ and using Lemma~\ref{lem:boost} bounds the
omitted energy
\[
 \tau=\sum_{\wt(c)>W}\widehat g(c)^2
 \le \frac{2^d}{2W}a_d(p)\le 2^{-(c_0-\lambda)B_m}.
\]
Let $u$ be the orthogonal projection of $g$ onto the characters indexed
by $\mathcal L=\{c:\wt(c)\le W\}$. We have
$\E_U[gu]=\norm{u}_2^2=1-\tau$ and $\norm{g-u}_2^2=\tau$.

\pa{A second moment under the output law}
Uniform orthogonality alone would leave the product $gu$ uncontrolled.
Under $P$ the Gram matrix of the retained characters is explicit.
For $c,c'\in\mathcal L$,
\[
 K_{c,c'}=\E_P[\chi_c\chi_{c'}]=(1-2p)^{\wt(c+c')},
\]
by independence of the inputs. It has unit diagonal. Each off-diagonal
row sum is at most
\[
 \xi=\sum_{0<\wt(b)\le 2W,\ b\in C_{d,r}}(1-2p)^{\wt(b)}
 \le \exp(-2^{\Omega(m)}).
\]
Indeed, for fixed $c$ the sums $c+c'$ are distinct, and
Lemma~\ref{lem:weights} applies with $\lambda/2$ for large $m$.
Using $2|xy|\le x^2+y^2$ on the cross terms gives
\[
 \E_U[(gu)^2]=\E_P[u^2]\le(1+\xi)\norm{u}_2^2=(1+\xi)(1-\tau).
\]
It follows that $\E_U[(gu-1)^2]\le\tau+\xi$. We conclude by
Cauchy--Schwarz that
\begin{equation}\label{eq:gram}
 \norm{P-U}_1=\E_U|g^2-1|
 \le \norm{g}_2\norm{g-u}_2+\norm{gu-1}_2
 \le \sqrt\tau+\sqrt{\tau+\xi}.
\end{equation}
This gives~\eqref{eq:variation}, uniformly in $d$.
\end{proof}

\section{Amplification by parallel slices}\label{sec:slices}

The variation estimate~\eqref{eq:variation} tends to zero, but an entropy
continuity bound would multiply it by a quantity of order $2^m$.
We strengthen the estimate by separating the contributions of independent
sets of input bits. The main point is to retain the same distribution
as the input to each error estimate, even when many partitions are used.

\subsection{One partition}

Return to $d=m$, write $P=P_{H_{m,r}X}$ and let $G=\F_2^k$.
Set $t=L$ and fix a block of $t$ of the $m$ coordinates specifying
an evaluation point. Fixing their values in all possible ways partitions
the evaluation points into $B=2^t$ parallel affine slices $S$. Write
$P_S$ for the law of $\sum_{x\in S}h_xX_x$, $V_S$ for the span of the
columns on $S$, and $U_S$ for the uniform law on $V_S$. Independence
and the affine restriction argument in Section~\ref{sec:shift} yield
\begin{equation}\label{eq:small}
 P=\mathop{\ast}_{S}P_S,\qquad
 \norm{P_S-U_S}_1\le\eps,\qquad \eps=2^{-\gamma B_m}.
\end{equation}
Here $\ast$ denotes convolution. The smaller syndrome group maps
isomorphically onto $V_S$, so~\eqref{eq:variation} applies on that span.

On signed measures define $E_S\mu=U_S\ast\mu$. These are commuting
projections of $\ell_1$ operator norm one. For a measure $\mu$ write
$\widehat\mu(c)=\sum_y\mu(y)\chi_c(y)$.
The Fourier multiplier of $E_S$ is one if $c$ vanishes on $S$ and
zero otherwise, since a character averages to zero on a subgroup
unless it is trivial there. Set $a=\lfloor2^{t/2}\rfloor$ and define
\[
 T=\sum_{\substack{J\ \mathrm{a\ set\ of\ slices}\\ |J|\le a}}
      \prod_{S\in J}(I-E_S)\prod_{S\notin J} E_S .
\]
For each character exactly one term of the unrestricted expansion
acts as the identity, namely the term indexed by the slices on which
the codeword is nonzero somewhere. Thus $T$ keeps exactly the
characters whose words meet at most $a$ slices. We have
\begin{equation}\label{eq:norm}
 \norm{T}_{1\to1}\le\sum_{j=0}^{a}\binom Bj2^j\le 3(2B)^a=:M.
\end{equation}
For the last bound write $2^j=B^{-j}(2B)^j$ and use $(1+1/B)^B<3$.

The complementary operator applied to $P$ obeys a much smaller bound.
The terms for all $J$ sum to the identity by expanding
$\prod_S((I-E_S)+E_S)$. In the term for $J$ applied to~\eqref{eq:small},
each convolution operator can act on its own factor. Since
$U_S\ast P_S=U_S$, the term equals
\[
 \left(\mathop{\ast}_{S\in J}(P_S-U_S)\right)
 \ast\left(\mathop{\ast}_{S\notin J} U_S\right).
\]
The norm of this signed measure is at most $\eps^{|J|}$ by
submultiplicativity. The spans $V_S$ may overlap. Only the input
coordinates in different slices have to be independent. For $B\eps<1$,
\begin{equation}\label{eq:discard}
 \norm{(I-T)P}_1\le \sum_{j>a}\binom Bj\eps^j
 \le 3(B\eps)^{a+1},
\end{equation}
using $\eps^j=B^{-j}(B\eps)^j$.

\subsection{Several partitions and the entropy bound}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Choose $\alpha>0$ so small that $\alpha b<\gamma/8$. Use
$s=\lfloor\alpha\log m\rfloor$ disjoint blocks of $t$ coordinate
indices. This is possible since $st=O(\sqrt m\log m)=o(m)$.
Let $T_1,\ldots,T_s$ be their projections and $Q=T_1\cdots T_s$.
The telescoping identity
\[
 I-Q=\sum_{i=1}^s T_1\cdots T_{i-1}(I-T_i)
\]
allows us to apply~\eqref{eq:discard} to the original $P$ in every term.
The preceding factors cost at most $M^s$ in norm. Therefore
\begin{equation}\label{eq:tel}
 \norm{P-QP}_1\le 3s M^s(B\eps)^{a+1}
 \le \exp(-2^{\Omega(\sqrt m)}).
\end{equation}
Indeed $\log M\le 2at$ for large $m$, so $s\log M\le 2\alpha b\, aB_m$.
Also $\log(B\eps)=t-\gamma B_m\le-\gamma B_m/2$ eventually.
The logarithm of the bound is at most $\log(3s)-\gamma aB_m/4$,
and $a=2^{\Omega(\sqrt m)}$. No independence between partitions was used.

Every word retained by $Q$ has its support in at most $a$ patterns of
each block of $t$ coordinates. The blocks use disjoint coordinate
indices, so the number of possible positions in that support is at most
\[
 a^s 2^{m-st}\le 2^{m-st/2}\le 2^{m-\lambda' B_m}
\]
for some fixed $\lambda'>0$. The signed measure $QP$ has mass one,
and its nonconstant Fourier coefficients are either zero or
$(1-2p)^{\wt(c)}$. Fourier inversion with the above normalization gives
\[
 \norm{QP-U_k}_1
 \le\sum_{c\ne0}|\widehat{QP}(c)|\le \exp(-2^{\Omega(m)})
\]
by Lemma~\ref{lem:weights}. Indeed each inverse character has absolute
value $1/|G|$ at every point after normalization. The triangle
inequality and~\eqref{eq:tel} now give
$\eta=\tfrac12\norm{P-U_k}_1\le\exp(-2^{\Omega(\sqrt m)})$.

Couple the output and a uniform string so that they differ with
probability $\eta$, by first matching their common mass. The conditional
entropy of the uniform string given the output is at most
$h_2(\eta)+\eta k$, by revealing whether they differ. Thus
\[
 \KL(P\Vert U_k)=k-H(P)\le h_2(\eta)+\eta k .
\]
Since $k\le 2^m$, $h_2(x)=O(\sqrt x)$ near zero and $2^{c\sqrt m}$
dominates $m$ for every fixed $c>0$, the bound follows with a possibly
smaller exponent constant.
\end{proof}

\section{Two channel consequences}\label{sec:apps}

\subsection{Strong secrecy on the binary symmetric wiretap channel}

Consider a memoryless channel with binary input, a receiver observing a
binary symmetric channel of crossover $p_b$, and an eavesdropper observing
one of crossover $p_e$, where $0\le p_b<p_e\le1/2$. Only the marginal
channels matter for the two criteria. A nested encoder assigns messages
to cosets of a smaller code $C_e$ in a larger code $C_b$ and transmits
a uniformly random word from the chosen coset.

\begin{corollary}\label{cor:secrecy}
Nested Reed--Muller codes achieve every limiting message rate strictly
between zero and $h_2(p_e)-h_2(p_b)$ with vanishing maximal message
error and $\sup_{P_M} I(M;Z)\to0$, where $Z$ is the eavesdropper's output.
\end{corollary}

\begin{proof}
For a desired rate in this interval choose limiting code rates
\[
 1-h_2(p_e)<R_e<R_b<1-h_2(p_b)
\]
with the prescribed difference. Choose Reed--Muller codes at these
rates, nested by degree for all sufficiently large $m$. Use a decoder
for $C_b$ that chooses a most likely noise representative for each
syndrome. It has the same word error probability on every codeword.
The block theorem of Abbe and Sandon~\cite[Theorem 1]{AS} gives vanishing
word error when $p_b>0$, which suffices for message recovery. At $p_b=0$
recovery is exact.

Let $H_e$ check $C_e$, let $N_e$ be the eavesdropper's noise vector,
and choose the representative $x_w$ for message $w$. Conditional on $w$,
the output law is constant on each coset of $C_e$ and
its syndrome is distributed as $H_ex_w+H_eN_e$. Uniform measure on the
whole space is also uniform within each coset. Grouping by syndrome,
with $k_e=n-\dim C_e$, yields
\[
 \KL(P_{Z\mid w}\Vert U_n)=\KL(P_{H_eN_e}\Vert U_{k_e}) .
\]
This tends to zero by Theorem~\ref{th:main}, uniformly in $w$. For
every message prior the average of the left side is
$I(M;Z)+\KL(P_Z\Vert U_n)$, proving the claim.
\end{proof}

For completeness, the upper endpoint is the secrecy capacity in
Wyner's degraded model~\cite{Wyner}. Couple the outputs by passing
the receiver's output $Y$ through a further independent binary
symmetric channel to generate $Z$. For a uniform message, reliability,
secrecy and data processing give
$H(M)\le I(X;Y\mid Z)+o(n)$, where $X$ is the transmitted word.
Indeed, $H(M\mid Y)=o(n)$ by the binary error event bound at bounded
rate. The right-hand information term equals
$H(Y)-H(Z)+n(h_2(p_e)-h_2(p_b))$. Since averaging translates can only
increase entropy, $H(Z)\ge H(Y)$.

\subsection{Block recovery on binary pure-state channels}

We give the short measurement argument underlying the
duality~\cite{Renes,Reng}. Up to phases and an isometry, two pure
output states with overlap of magnitude $1-2p$ have the form
\[
 |\psi_b\rangle=\sqrt{1-p}\,|0\rangle+(-1)^b\sqrt p\,|1\rangle,
 \qquad b\in\F_2,\quad 0<p\le1/2 .
\]
Indeed the two pairs have identical Gram matrices. The symmetric
Holevo information is $h_2(p)$, since the equal mixture has eigenvalues
$1-p,p$ and each output is pure. The uniform prior maximizes the
mixture entropy by symmetry and concavity.

\begin{corollary}\label{cor:pure}
For a memoryless channel with the two pure states above, the codes
$C_{m,r}$ of Theorem~\ref{th:main} admit collective measurements with
maximal block error at most $\exp(-2^{\Omega(\sqrt m)})$.
\end{corollary}

\begin{proof}
Put $H=H_{m,r}$ and $k=k(m,r)$. The codeword $wH$ produces the state
\[
 \sum_{x\in\F_2^n}(-1)^{w\cdot Hx}\sqrt{\Prob(X=x)}\,|x\rangle
   =\sum_{y\in\F_2^k}(-1)^{w\cdot y}\sqrt{P(y)}\,|v_y\rangle ,
\]
where $X$ has independent Bernoulli$(p)$ entries, $P=P_{HX}$, and
$|v_y\rangle$ is the normalized positive superposition on the fiber
$Hx=y$ with amplitudes proportional to $\sqrt{\Prob(X=x)}$.
All fibers have positive mass and they are disjoint. The $|v_y\rangle$
are therefore orthonormal. Measure in the orthonormal basis of their
span given by
\[
 |b_w\rangle=2^{-k/2}\sum_y(-1)^{w\cdot y}|v_y\rangle .
\]
The outcome corresponding to the orthogonal complement has probability
zero. Since $\sqrt{uv}\ge\min(u,v)$ for nonnegative $u,v$, every $w$
has success probability
\[
 \left(\sum_y\sqrt{P(y)U_k(y)}\right)^2
 \ge \left(1-\tfrac12\norm{P-U_k}_1\right)^2.
\]
Thus the error is at most $\norm{P-U_k}_1$, which has the claimed
bound by the proof of Theorem~\ref{th:main}.
\end{proof}

The $O(n\log n)$ cost applies to extraction. The channel results give
no efficiency guarantee for the two decoders.

\clearpage
\appendix
\section{Scope of formal verification}\label{sec:formal}

The accompanying \href{https://github.com/guyz/papers/tree/main/2026/reed-muller-extraction}{proof files}
use Lean 4.36.0 and Mathlib. They verify the following finite inequalities
in the argument. Each paragraph gives a namespace followed by its
theorem names. The imports supply finite sums and products,
Cauchy--Schwarz, elementary real algebra, square roots and logarithms.

\pa{\code{Shift} and \code{Boost}}
For a pair of nonnegative masses with positive sum, \code{Shift.pair}
and \code{Shift.affinity} give the reproducing identity and the
square-root inequality. Theorems \code{cauchy}, \code{averagedTest}
and \code{support} in \code{Shift} handle weighted finite averages
given the cross moments or support probabilities.
\code{Shift.splitBias} is the scalar variance identity.
\code{Shift.lowEnergy} and \code{Boost.diagonal} bound energy where
the squared multipliers have a positive lower bound, assuming the
diagonal Parseval equalities and conditional second-moment inequality.
\code{Boost.coarse} and \code{Shift.restriction} sum the coefficient
bounds given the local energies and support bounds.
\code{Boost.decay} iterates a fixed nonnegative contraction starting
at most at one.

\pa{\code{Density}}
\code{tail} bounds discarded energy from a weighted moment.
\code{expansion} and \code{gram} expand the second moment and bound a
symmetric quadratic form given absolute row sums. \code{variation}
proves~\eqref{eq:gram} for finite probability weights from the stated
norm, cross moment and Gram estimate.

\pa{\code{Slices} and \code{Boost}}
In a commutative ring, \code{Slices.expansion} and \code{Slices.factor}
give the partition expansion and its factorization assuming
$u_i p_i=u_i$. Given a nonnegative subadditive, submultiplicative
mass taking $0,1$ to $0,1$, the theorems \code{sumMass},
\code{productMass}, \code{massBound}, \code{discarded} and
\code{telescope} in \code{Slices} bound the sums, products and composition
using the individual factor bounds. \code{Slices.mask} evaluates the
projection on scalar zero-one multipliers. \code{Boost.tilt},
\code{Boost.upper}, \code{Boost.lower} and \code{Boost.balance} give
the binomial and product estimates under the indicated scalar bounds.

\pa{\code{FiniteLaw}}
\code{convolution} gives the $\ell_1$ product inequality on a finite
abelian group. \code{synthesis} bounds a finite expansion with functions
bounded by one. \code{affinityError} bounds one minus squared affinity
for two probability laws. \code{mixture} proves the information identity
for positive laws and a specified mixture, in natural logarithms.

The written proof supplies the code and character identifications, the
entropy arguments, the probabilistic and Fourier hypotheses, the
low-weight count, the asymptotic choices, and the channel constructions.
Theorem~\ref{th:main} and its corollaries have no end-to-end Lean
derivation. The separate exact finite computations test examples only.


\begin{thebibliography}{99}
\small
\bibitem{AS} E. Abbe and C. Sandon.
A proof that Reed--Muller codes achieve Shannon capacity on symmetric
channels. \ax{2304.02509}, 2023.
\bibitem{KLP} T. Kaufman, S. Lovett and E. Porat.
\href{https://doi.org/10.1109/TIT.2012.2184841}{Weight distribution and list-decoding size of Reed--Muller codes}.
\emph{IEEE Transactions on Information Theory} 58(5), 2012.
\bibitem{MP} A. Mandal and H. D. Pfister.
Reed--Muller codes on CQ channels via a new correlation bound for
quantum observables. \ax{2502.03785v3}, 2026.
\bibitem{PBsmooth} M. Pathegama and A. Barg.
\href{https://doi.org/10.3390/e25111515}{Smoothing of binary codes,
uniform distributions, and applications}.
\emph{Entropy} 25(11), 1515, 2023. \ax{2308.11009v2}.
\bibitem{PB} M. Pathegama and A. Barg.
\href{https://doi.org/10.1109/TIT.2025.3577765}{R\'enyi divergence
guarantees for hashing with linear codes}.
\emph{IEEE Transactions on Information Theory} 71(8), 2025.
We use the numbering of \ax{2405.04406v2}.
\bibitem{RP} G. Reeves and H. D. Pfister.
Reed--Muller codes on BMS channels achieve vanishing bit-error
probability for all rates below capacity. \ax{2110.14631}, 2021.
\bibitem{Renes} J. M. Renes.
Duality of channels and codes. \emph{IEEE Transactions on Information Theory}
64(1), 577--592, 2018. \ax{1701.05583}.
\bibitem{Reng} N. Rengaswamy and H. D. Pfister.
A semiclassical proof of duality between the classical BSC and the
quantum PSC. \ax{2103.09225}, 2021.
\bibitem{SS} O. Sberlo and A. Shpilka.
On the performance of Reed--Muller codes with respect to random
errors and erasures. \emph{SODA}, 2020. \ax{1811.12447}.
\bibitem{Wyner} A. D. Wyner.
\href{https://doi.org/10.1002/j.1538-7305.1975.tb02040.x}{The wire-tap channel}.
\emph{Bell System Technical Journal} 54(8), 1355--1387, 1975.
\end{thebibliography}
\end{document}